\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={The Last Exception for Two-Colour Rado Numbers of x + y + c = kz for Every k >= 3},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05D10, 11B75},
  pdfkeywords={Rado numbers, generalized Schur numbers, Ramsey theory on the integers, reflection argument, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\DeclareMathOperator{\LB}{LB}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{boundaryLB}{8, 11, 19, 23, 34, 39, 53}{%
  \ifstrequal{#1}{boundaryR}{9, 12, 20, 24, 35, 40, 54}{%
  \ifstrequal{#1}{boundaryTriples}{32{,}956}{%
  \ifstrequal{#1}{bridgeChecks}{49{,}191}{%
  \ifstrequal{#1}{comparisonCurve}{}{%
  \ifstrequal{#1}{cutoffs}{13, 30, 66, 104, 183, 250, 388, 492}{%
  \ifstrequal{#1}{exceptionCounts}{10, 9, 48, 33, 147, 94, 317}{%
  \ifstrequal{#1}{fiveBefore}{64}{%
  \ifstrequal{#1}{fiveCutoff}{66}{%
  \ifstrequal{#1}{fiveExceptions}{48}{%
  \ifstrequal{#1}{fiveLB}{19}{%
  \ifstrequal{#1}{fiveLast}{65}{%
  \ifstrequal{#1}{fiveR}{20}{%
  \ifstrequal{#1}{fiveRows}{86}{%
  \ifstrequal{#1}{grid}{}{%
  \ifstrequal{#1}{gridRows}{952}{%
  \ifstrequal{#1}{omitted}{10}{%
  \ifstrequal{#1}{ratio1000}{4.004}{%
  \ifstrequal{#1}{ratio30}{4.140}{%
  \ifstrequal{#1}{ratio5}{4.470}{%
  \ifstrequal{#1}{tableRows}{13}{%
  \ifstrequal{#1}{witnessBits}{1,0,0,1,0,1,1,0}{%
  \ifstrequal{#1}{witnessTriples}{11}{%
  \ifstrequal{#1}{workedSolutions}{(1,1,5), (1,4,6), (2,3,6), (1,7,7), (2,6,7), (3,5,7), (4,4,7), (3,8,8), (4,7,8), (5,6,8)}{%
  \ifstrequal{#1}{workedTriples}{10}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{boundaryTriples}{thirty-two thousand nine hundred fifty-six}{%
  \ifstrequal{#1}{bridgeChecks}{forty-nine thousand one hundred ninety-one}{%
  \ifstrequal{#1}{fiveBefore}{sixty-four}{%
  \ifstrequal{#1}{fiveCutoff}{sixty-six}{%
  \ifstrequal{#1}{fiveExceptions}{forty-eight}{%
  \ifstrequal{#1}{fiveLB}{nineteen}{%
  \ifstrequal{#1}{fiveLast}{sixty-five}{%
  \ifstrequal{#1}{fiveR}{twenty}{%
  \ifstrequal{#1}{fiveRows}{eighty-six}{%
  \ifstrequal{#1}{gridRows}{nine hundred fifty-two}{%
  \ifstrequal{#1}{omitted}{ten}{%
  \ifstrequal{#1}{tableRows}{thirteen}{%
  \ifstrequal{#1}{witnessTriples}{eleven}{%
  \ifstrequal{#1}{workedTriples}{ten}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{thresholds}{%
3 & 12 & 13 & 8 & \textendash & \textendash \\
4 & 28 & 30 & 11 & \textendash & \textendash \\
5 & 65 & 66 & 19 & 295 & 4.470 \\
6 & 102 & 104 & 23 & 498 & 4.788 \\
7 & 182 & 183 & 34 & 777 & 4.246 \\
8 & 248 & 250 & 39 & 1144 & 4.576 \\
9 & 387 & 388 & 53 & 1611 & 4.152 \\
10 & 490 & 492 & 59 & 2190 & 4.451 \\
11 & 704 & 705 & 76 & 2893 & 4.104 \\
12 & 852 & 854 & 83 & 3732 & 4.370 \\
30 & 13{,}470 & 13{,}472 & 479 & 55{,}770 & 4.140 \\
100 & 499{,}900 & 499{,}902 & 5099 & 2{,}019{,}900 & 4.041 \\
1000 & 499{,}999{,}000 & 499{,}999{,}002 & 500{,}999 & 2{,}001{,}999{,}000 & 4.004 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[The Last Exception for Two-Colour Rado Numbers...]{The Last Exception for Two-Colour Rado Numbers of $x + y + c = kz$ for Every $k \ge 3$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 6, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/rado-numbers-last-exception}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For $x+y+c=kz$ with $k\ge3$, we determine the last nonnegative constant for which the two-colour Rado number exceeds the two-block lower bound. A constant is valid when $k$ is odd or $c$ is even. The last exception is $c^*(k)=k(k^2+k-4)/2$ for odd $k$ and $k(k^2-2)/2$ for even $k$. Above it every valid constant attains the bound. At the exception an explicit colouring avoids monochromatic solutions on the lower-bound interval. One more point forces a solution, giving $R(c^*(k),k)=\mathrm{LB}(c^*(k),k)+1$. The least valid cutoff is therefore $c^*(k)+1$ for odd $k$ and $c^*(k)+2$ for even $k$, giving $\nu(5)=66$ as conjectured by Kim, Song, and Hwang. Reflecting the interval changes the equation to $x+y=kz+b$. We give forcing lengths for $b\ge k+1$ and for $1\le b\le k$, with even $b$ required when $k$ is even. An arithmetic comparison shows that the original interval contains the required forcing interval in either case. Core Lean checks all seven numbered results. Companion page and archive: \url{https://mathdiscoveries.org/results/rado-numbers-last-exception}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Colour the integers from $1$ to $n$ red or blue, allowing repeated entries in a solution of $x+y+c=kz$. The two-colour Rado number $R(c,k)$ is the least $n$ at which every colouring contains a monochromatic solution. Throughout, $k\ge3$ and $c\ge0$ unless a sign is specified. Jones and Schaal~\cite{js2004} established that $R(c,k)$ exists precisely when $k$ is odd or $c$ is even (otherwise colouring by parity avoids every solution), and we call such $c$ valid for $k$.

The two-block colouring of Martinelli and Schaal~\cite{ms2007} (Lemma~2, p.~36) is stated for positive $c$ and $k$, but it also works at $c=0$, as the proof of Theorem~\ref{thm:main} shows. For valid $c$ it gives
\begin{equation}\label{eq:lb}
R(c, k) \ge \LB(c, k) := \left\lceil \frac{2\lceil (c + 2)/k \rceil + c}{k} \right\rceil.
\end{equation}
An \emph{exception} is a valid $c$ at which this inequality is strict. Equality holds for $k=3$ from $c=13$ onward~\cite{ksw2009}, for $k=4$ and even $c\ge34$~\cite{guo2010}, and for every $k\ge5$ at valid $c\ge2k^3+2k^2-k$~\cite{ksh2023}. Kim, Song, and Hwang asked how far this endpoint can be lowered and conjectured that $\nu(5)=66$. Settling it also requires a colouring that survives at the last exception.

We determine the exact last exception $c^*(k)$ for every integer $k \ge 3$ by an elementary reflection proof that uses no computer search and does not invoke the threshold theorem of~\cite{ksh2023}. Define
\begin{equation}\label{eq:cstar}
c^*(k) :=
\begin{cases}
\dfrac{k(k^2 + k - 4)}{2}, & \text{if } k \text{ is odd}, \\[6pt]
\dfrac{k(k^2 - 2)}{2}, & \text{if } k \text{ is even}.
\end{cases}
\end{equation}

\begin{highlightbox}
\begin{theorem}[Exact Last Exception for Every $k \ge 3$]\label{thm:main}
Let $k \ge 3$ be an integer, and define $c^*(k)$ by~\eqref{eq:cstar} and $\LB(c, k)$ by~\eqref{eq:lb}. Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item For every valid integer $c > c^*(k)$ (that is, $k$ odd or $c$ even), the two-colour Rado number of $x + y + c = kz$ satisfies $R(c, k) = \LB(c, k)$.
\item At $c = c^*(k)$ (which is valid for every $k \ge 3$), there exists a $2$-colouring of $\{1, \dots, \LB(c^*(k), k)\}$ with no monochromatic solution of $x + y + c^*(k) = kz$. In particular, $\{1, \dots, \LB(c^*(k), k)\}$ is not forced, so any Rado number $R$ for $(c^*(k), k)$ satisfies $R > \LB(c^*(k), k)$.
\end{enumerate}
\end{theorem}
\end{highlightbox}

\begin{corollary}[Threshold Characterization $\nu(k)$]\label{cor:nu_iff}
For every integer $k \ge 3$ and every integer $v \ge 0$, the property ``$R(c, k) = \LB(c, k)$ for every valid $c \ge v$'' holds if and only if $v > c^*(k)$. Consequently, the least integer threshold is $c^*(k) + 1$, and the least valid threshold $\nu(k)$ (matching the convention $\nu(4) = 30$ of~\cite{ksh2023}) is
\[
\nu(k) =
\begin{cases}
c^*(k) + 1 = \dfrac{k(k^2 + k - 4)}{2} + 1, & \text{if } k \text{ is odd}, \\[6pt]
c^*(k) + 2 = \dfrac{k(k^2 - 2)}{2} + 2, & \text{if } k \text{ is even}.
\end{cases}
\]
\end{corollary}

For $3\le k\le10$, the least valid cutoffs are $\val{cutoffs}$; already at $k=4$ the least valid cutoff exceeds the least integer one.

\begin{corollary}[Resolution of the Conjecture $\nu(5) = 66$]\label{cor:nu5}
For $k = 5$, $R(c, 5) = \LB(c, 5)$ holds for every valid $c \ge 66$ (in particular $R(66, 5) = 19$), whereas it fails for $c = 65$ (since $[1, 19]$ admits a good $2$-colouring for $x + y + 65 = 5z$). Thus $\nu(5) = 66$.
\end{corollary}

The proof of Part~(1) reflects $[1,N]$, $N=\LB(c,k)$, by $x\mapsto N+1-x$, turning $x+y+c=kz$ into the reflected equation $x+y=kz+b$ with $b=c-(k-2)(N+1)$, for which we prove two unconditional forcing theorems.

\begin{theorem}[Reflected-Equation Forcing for $b \ge k + 1$]\label{thm:reflected-large}
Let $k \ge 3$ and $b \ge k + 1$, with $b$ even if $k$ is even. Set $h_0(k, b) = \lceil (k + b)/2 \rceil$ and $n_1(k, b) = \lceil (k h_0(k, b) + b)/2 \rceil$. Then every $2$-colouring of $\{1, \dots, n_1(k, b)\}$ contains a monochromatic solution of $x + y = kz + b$.
\end{theorem}

\begin{theorem}[Reflected-Equation Forcing for $1 \le b \le k$]\label{thm:reflected-small}
Let $k \ge 3$ and $1 \le b \le k$, with $b$ even if $k$ is even. Let $j_0(k, b) \in \{k + 1, k + 2\}$ be the least integer $j \ge k + 1$ such that $kj + b$ is even, and set $N_2(k, b) = (k j_0(k, b) + b)/2$. Then every $2$-colouring of $\{1, \dots, N_2(k, b)\}$ contains a monochromatic solution of $x + y = kz + b$.
\end{theorem}

Substituting $c=-b$ in the negative-constant bound of Martinelli and Schaal~\cite{ms2007} (Lemma~3, p.~37) gives $R(-b,k)\ge n_1(k,b)$, and Theorem~\ref{thm:reflected-large} supplies the reverse inequality for every parity-compatible $b\ge k+1$. For $k = 3$ this equality, $R(-b, 3) = n_1(3, b)$ for $b \ge 4$, was conjectured by Martinelli and Schaal~\cite{ms2007} (p.~41) and proved by K\'ezdy, Snevily, and White~\cite{ksw2009}.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/discovery_architecture.png}

\caption{Left, for valid $c>c^*(k)$ the reflected forcing interval fits inside $[1,\LB(c,k)]$. Centre, at $c=c^*(k)$ an explicit colouring of $[1,L]$, $L=\LB(c^*(k),k)$, avoids every monochromatic solution. Right, one more point changes the reflected offset from $k$ to $2$ and forces a solution on $[1,L+1]$ (Theorem~\ref{thm:boundary-value}).}
\label{fig:arch}
\end{figure}

First, Section~\ref{sec:defs} follows two adjacent constants through one interval. Second, Section~\ref{sec:proof} isolates the part of the reflection argument that depends on the interval length; this treats both parities of $k$ at once and explains why one more point suffices at the exception.

\section{Definitions, Notation, and Worked Examples}\label{sec:defs}

Write $\mathbb{N} = \{0, 1, 2, \dots\}$ and $[a, b] = \{m \in \mathbb{Z} : a \le m \le b\}$, and fix integers $k \ge 3$ and $c \ge 0$. A $2$-colouring is a function $\chi : \mathbb{N} \to \{\text{false}, \text{true}\}$, with values called \emph{blue} and \emph{red}, or $0$ and $1$. We adopt the exact predicates of \texttt{Rado\penalty5000{}Nu/\allowbreak{}Rado\penalty5000{}Nu.lean}:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $\mathrm{Valid}(c, k)$ holds if $k \equiv 1 \pmod{2}$ or $c \equiv 0 \pmod{2}$.
\item $\mathrm{HasMono}(c, k, n, \chi)$ holds if there exist $x, y, z \in [1, n]$ with $x + y + c = kz$ and $\chi(x) = \chi(y) = \chi(z)$.
\item $\mathrm{Forced}(c, k, n)$ holds if $\mathrm{HasMono}(c, k, n, \chi)$ holds for every $\chi : \mathbb{N} \to \{\text{false}, \text{true}\}$.
\item $\mathrm{IsRado}(c, k, R)$ holds when $\mathrm{Forced}(c, k, R)$ holds while $\mathrm{Forced}(c, k, n)$ fails for all $n < R$. Since $\mathrm{Forced}(c, k, 0)$ is false, any such $R$ is unique and satisfies $R \ge 1$; we write $R(c, k) = R$.
\end{itemize}
For the reflected equation $x + y = kz + b$ ($b \ge 1$) on $[1, N]$, a colouring $\chi$ is \emph{good} (predicate $\mathrm{Good}(k, b, N, \chi)$) if there is no triple $(x, y, z) \in [1, N]^3$ with $x + y = kz + b$ and $\chi(x) = \chi(y) = \chi(z)$.

\paragraph{Convention on $\nu(k)$ for even $k$.}
For even $k$, $c^*(k)=k(k^2-2)/2$ is even, so $c^*(k)+1$ is not valid. The Remark of~\cite{ksh2023} quotes both $\nu(2)=1$, the least positive integer, and $\nu(4)=30=c^*(4)+2$, the least \emph{valid} integer. Corollary~\ref{cor:nu_iff} states both readings: the least integer threshold is $c^*(k)+1$, and the least valid threshold is $\nu(k)=c^*(k)+2$.

\paragraph{Two adjacent constants.}
For $k=3$, the lower bound is $8$ at both $c=12$ and $c=13$. Colour $[1,4]$ blue and $[5,7]$ red; at $c=13$ every solution has $z\ge5$, whereas two red inputs require $3z\ge23$, so no solution is monochromatic. Now include $8$ and take $1$ blue by symmetry. Of the $\val{workedTriples}$ solutions with $x\le y$, the triples $(1,1,5)$ and $(1,7,7)$ force $5$ and $7$ red, and then $(3,5,7)$ and $(4,4,7)$ force $3$ and $4$ blue. In turn $(1,4,6)$ forces $6$ red, $(2,6,7)$ forces $2$ blue, and $(5,6,8)$ forces $8$ blue, which leaves the triple $(3,8,8)$ blue. This proves $R(13,3)=8$ by hand. At $c=12$, by contrast, the colouring $(\val{witnessBits})$ of $[1,8]$ leaves none of the $\val{witnessTriples}$ solutions with $x\le y$ monochromatic, while Theorem~\ref{thm:boundary-value} forces a solution at length $9$. Consequently $R(12,3)=9$, although the lower bound is the same at both constants.

\section{Proof of the Main Results}\label{sec:proof}

\subsection{Forcing Lemmas for the Reflected Equation}

Fix integers $k \ge 3$, $b \ge 1$ with $b$ even whenever $k$ is even, and $N \ge 1$, and take a good $2$-colouring $\chi$ of $[1, N]$ for $x + y = kz + b$ with $\chi(1)$ blue, by symmetry of the two colours. We use the \emph{forcing rule}: if $(x, y, z) \in [1, N]^3$ satisfies $x + y = kz + b$ and two of its positions share a colour, the remaining entry has the opposite colour; in particular, a solution $(x, x, z)$ gives $x$ and $z$ opposite colours.

Put $H := \lfloor (2N - b)/k \rfloor$, the largest $z$ occurring in a solution inside $[1, N]^3$. For any integer $j$ with $kj + b$ even, put $x_j := (kj + b)/2$; whenever $i \equiv j \pmod{2}$ and $x_i, x_j, (i+j)/2 \in [1, N]$, the triple $(x_i, x_j, (i + j)/2)$ is a solution because $x_i + x_j = k(i + j)/2 + b$, and $x_j \le N$ holds precisely when $j \le H$. The index $H^*$ is the largest integer $j \le H$ such that $kj + b$ is even ($H^* = H$ if $k$ is even; $H^* \in \{H - 1, H\}$ if $k$ is odd), and put $h_0 := \lceil (k + b)/2 \rceil$. Write $b = k m_1 + s_1$ with $2 \le s_1 \le k + 1$, so $m_1 = \lfloor (b - 2)/k \rfloor \ge -1$ (with $m_1 = -1$ only when $b = 1$, giving $s_1 = k + 1$). Finally, $t$ denotes the least red integer in $[1, N]$ when one exists.

\paragraph{Step 1 (Upper bound on $t$, Lemma~0).}
\emph{If $h_0 \le N$, then a red integer exists and $2 \le t \le h_0$.} Since $k + b - h_0 = \lfloor (k + b)/2 \rfloor \in \{h_0 - 1, h_0\} \subseteq [1, h_0]$, the triple $(h_0, k + b - h_0, 1)$ is a solution in $[1, h_0]^3$. As $1$ is blue, $[1, h_0]$ cannot be entirely blue, so $2 \le t \le h_0$ (\texttt{Rado\penalty5000{}Nu.\allowbreak{}lemma0}). In Steps~2--4 we assume $2 \le t \le N$, $[1, t - 1]$ is blue, and $t$ is red.

\paragraph{Step 2 (Spreading, Lemma~S).}
\emph{Every integer $z$ with $t \le z \le H^*$ is red.} Put $Q = \{j \in \mathbb{Z} : j \equiv H^* \pmod{2}\}$. For $j\in Q$ the difference $k(j-H^*)$ is even, so $kj+b$ is even because $kH^*+b$ is. Take $q$ least in $Q$ with $q \ge t$, so $q \in \{t, t + 1\}$, and put $a = q - 2 \ge 0$. If $H^* < q$, then $H^* \le q - 2 \le t - 1$ (since $H^*, q \in Q$) and the claim is vacuous, so assume $q \le H^*$. Also $x_a \ge 1$: if $a \ge 1$ then $k a + b \ge 4$, while if $a = 0$ then $0 \in Q$ forces $b$ even, so $b \ge 2$ and $x_0 = b/2 \ge 1$.

\emph{Base.} If $q = t$, then $(x_t, x_t, t)$ forces $x_t$ blue because $t$ is red, and $(x_{t-2}, x_t, t - 1)$, with $t - 1$ and $x_t$ blue, forces $x_a = x_{t-2}$ red. If $q = t + 1$, then $(x_{t-1}, x_{t-1}, t - 1)$ forces $x_a = x_{t-1}$ red because $t - 1$ is blue, and $(x_{t-1}, x_{t+1}, t)$, with $t$ and $x_{t-1}$ red, forces $x_q = x_{t+1}$ blue. In both cases $x_a$ is red and $x_q$ is blue.

\emph{Induction.} Take $i \in Q$ with $q \le i \le H^*$ and assume $x_j$ is blue for all $j \in Q \cap [q, i]$. Then every $z \in [t, i]$ is red: $z = t$ by hypothesis, $z \in Q \cap [q, i]$ by $(x_z, x_z, z)$, and $z \in (t, i) \backslash Q$ by $(x_{z-1}, x_{z+1}, z)$, since $z \pm 1 \in Q \cap [q, i]$. If furthermore $i + 2 \le H^*$, then $z' := (i + 2 + a)/2$ is an integer with $q = a + 2 \le z' \le i$, so $z'$ is red, and because $x_a$ is red, $(x_a, x_{i+2}, z')$ forces $x_{i+2}$ blue. By induction $x_j$ is blue for all $j \in Q \cap [q, H^*]$, and every $z \in [t, H^*]$ is red. Every index used lies in $[0, H^*]$, so every number lies in $[1, N]$ (\texttt{Rado\penalty5000{}Nu.\allowbreak{}lemma\penalty5000{}S}).

\paragraph{Step 3 (Two red images, Lemma~E).}
\emph{If $t + 1 \le H$, $s_1 \le 2t - 2$, and either (i)~$m_1 \le t - 2$, or (ii)~$m_1 \ge t - 1$, $k + b - 1 \le N$, and $m_1 + 2 \le H^*$, then $\chi$ is not good.}

Set $w := \max(2, t - m_1)$ and $z_0 := w + m_1$. We have $2 \le w \le 2t - 2$: if $m_1 \ge 0$ then $w \le t \le 2t - 2$, whereas if $m_1 = -1$ then $b = 1$ and $s_1 = k + 1 \le 2t - 2$ implies $t \ge 3$ and $w = t + 1 \le 2t - 2$. Choose $u_a = \lfloor s_1/2 \rfloor$, $u_b = \lceil s_1/2 \rceil$, $z_a = \lfloor w/2 \rfloor$, and $z_b = \lceil w/2 \rceil$; since $2 \le s_1, w \le 2t - 2$, all four lie in $[1, t - 1]$ and are blue. Put $e_a := k z_a + b - u_a$ and $e_b := k z_b + b - u_b$. As $z_a,z_b\ge1$ and $u_a,u_b\le\lceil(k+1)/2\rceil\le k$, both images are at least $b$, and $e_a + e_b = k w + 2b - s_1 = k(w + m_1) + b = k z_0 + b$. In case~(i), $w = t - m_1$ and $z_0 = t$, which is red. From $2z_a\le w$, $2u_a\ge s_1-1$, $2z_b\le w+1$, and $2u_b\ge s_1$ we get $e_a, e_b \le (k(w + 1) + 2b - s_1)/2 = (k(t + 1) + b)/2 \le N$, because $t + 1 \le H$. So $(u_a, e_a, z_a)$ and $(u_b, e_b, z_b)$ force $e_a$ and $e_b$ red, and $(e_a, e_b, t)$ is a red solution. In case~(ii), $w = 2$, $z_a = z_b = 1$, $e_a, e_b \le k + b - 1 \le N$, and $z_0 = m_1 + 2 \in (t, H^*]$ is red by Step~2; again $e_a$ and $e_b$ are forced red, and $(e_a, e_b, z_0)$ is a red solution (\texttt{Rado\penalty5000{}Nu.\allowbreak{}lemma\penalty5000{}E1}, \texttt{Rado\penalty5000{}Nu.\allowbreak{}lemma\penalty5000{}E2}).

\paragraph{Step 4 (Clash at $k + 1$, Lemma~F).}
\emph{If $t \le k$, $H^* \ge k + 1$, and $e := k(t - 1) + b - x \le N$, where $x := \min(t - 1, H^* - k)$, then $\chi$ is not good.} Here $1 \le x \le t - 1$, so $x$ is blue, while $y := x + k$ satisfies $t < k + 1 \le y \le H^*$ and is red by Step~2. Also $e \ge k + b - (t - 1) \ge 2$, and since $x$ and $t - 1$ are blue, $(x, e, t - 1)$ forces $e$ red. But $y + e = (x + k) + k(t - 1) + b - x = kt + b$, so $(y, e, t)$ is a red solution (\texttt{Rado\penalty5000{}Nu.\allowbreak{}lemma\penalty5000{}F}).

\subsection{Proofs of Theorems~\ref{thm:reflected-large} and~\ref{thm:reflected-small}}

\begin{proof}[Proof of Theorem~\ref{thm:reflected-large}]
Here $b \ge k + 1$ and $N = n_1(k, b) = \lceil (k h_0 + b)/2 \rceil$. Then $2N - b \in \{k h_0, k h_0 + 1\}$, so $H = h_0 \ge k + 1$ and $m_1 \ge 0$. From $h_0 \ge (k + b)/2$ we have
\begin{equation}\label{eq:I1}
4N \ge 2(k h_0 + b) \ge k^2 + (k + 2)b,
\end{equation}
and hence $4N - 4(k + b - 1) \ge (k - 2)^2 + b(k - 2) \ge 0$, giving $k + b - 1 \le N$. Assume, for contradiction, that $\chi$ is good on $[1, N]$ with $1$ blue. Step~1 gives $2 \le t \le h_0$, and there are three cases.

\emph{Case 1: $t = h_0$.} Then $[1, h_0 - 1]$ is blue and $h_0 - 1 \ge k$. For each $v \in \{N - 1, N\}$, put $z = \lceil (v - b + 1)/k \rceil$ and $x = kz + b - v$, so $1 \le x \le k \le h_0 - 1$. By~\eqref{eq:I1}, $4N \ge k^2 + (k + 2)b \ge 4b + 4$, so $v \ge N - 1 \ge b$ and $z \ge 1$. Moreover $v \le N \le (k h_0 + b + 1)/2 \le k(h_0 - 1) + b - 1$, since $k(h_0 - 2) + b - 3 \ge 0$, so $z \le h_0 - 1$. With $x$ and $z$ blue, $(x, v, z)$ forces $v$ red. Consequently $N - 1$, $N$, and $h_0 = t$ are all red, and $(N, N, h_0)$ or $(N - 1, N, h_0)$ is a red solution according as $k h_0 + b$ is even or odd.

\emph{Case 2: $t \le h_0 - 1$ and $s_1 \le 2t - 2$.} Then $t + 1 \le H$. If $m_1 \le t - 2$, Step~3(i) applies. Otherwise $m_1 \ge t - 1 \ge 1$, we already have $k + b - 1 \le N$, and $H^* \ge h_0 - 1 \ge (k + k m_1 + 2)/2 - 1 = k(m_1 + 1)/2 \ge m_1 + 2$ since $(k - 2)(m_1 + 1) \ge 2$, so Step~3(ii) applies.

\emph{Case 3: $t \le h_0 - 1$ and $s_1 \ge 2t - 1$.} Then $s_1 \ge 3$ and $t \le (s_1 + 1)/2 \le (k + 2)/2 \le k$. We verify $H^* \ge k + 1$: otherwise, since $H = h_0 \ge k + 1$ and $H^* \ge H - 1$, we must have $h_0 = k + 1$ and $H^* = k$, forcing $k$ odd and $k(k + 1) + b$ odd, hence $b$ odd; combined with $h_0 = k + 1$ this forces $b \in \{k + 1, k + 2\}$ and therefore $b = k + 2$, giving $s_1 = 2$, contradicting $s_1 \ge 3$. It remains to check $e \le N$ in Step~4 with $x = \min(t - 1, H^* - k)$:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item If $H^* \ge k + t - 1$, then $x = t - 1$ and $e = (k - 1)(t - 1) + b$. By~\eqref{eq:I1}, it suffices that $4(k - 1)(t - 1) \le k^2 + (k - 2)b$; using $t - 1 \le k/2$ and $b \ge k + 1$, the left side is at most $2k^2 - 2k$ while the right side is at least $2k^2 - k - 2$, as required for $k \ge 3$.
\item If $k + 1 \le H^* \le k + t - 2$, then $(k + k m_1 + s_1)/2 \le h_0 \le H^* + 1 \le k + t - 1 \le k + (s_1 - 1)/2$, forcing $k m_1 \le k - 1$, hence $m_1 = 0$ and $b = s_1 \le k + 1$, so $b = k + 1$, $h_0 = k + 1 = H^*$ ($k$ odd), and $t \le (k + 1)/2$. Here $x = 1$ and $e = k(t - 1) + k = kt \le k(k + 1)/2 \le (k + 1)^2/2 = N$.
\end{itemize}
In both subcases Step~4 yields a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reflected-small}]
Here $1 \le b \le k$ and $N = N_2(k, b) = x_{j_0}$, so $H = H^* = j_0 \ge k + 1$, $h_0 \le k < H$, and $N \ge (k(k + 1) + b)/2 \ge h_0$. Take $\chi$ good on $[1, N]$ with $1$ blue. Step~1 gives $2 \le t \le h_0 \le k$, so $t + 1 \le H$. If $b \ge 2$, then $m_1 = 0$ and $s_1 = b$. If $b = 1$, then $m_1 = -1$, $s_1 = k + 1$, and $s_1 \le 2t - 2$ is impossible because $t \le h_0 = (k + 1)/2$ ($k$ is odd when $b = 1$).
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item If $s_1 \le 2t - 2$, then $b \ge 2$ and $m_1 = 0 \le t - 2$, so Step~3(i) gives a contradiction.
\item If $s_1 \ge 2t - 1$, then $x = \min(t - 1, H^* - k) \ge 1$ and $e \le k(t - 1) + b - 1$. When $b \ge 2$, we have $t - 1 \le (b - 1)/2$ and $e \le (k + 2)(b - 1)/2 \le (k + 2)(k - 1)/2 < (k(k + 1) + b)/2 \le N$. When $b = 1$, $t - 1 \le (k - 1)/2$ and $e \le k(k - 1)/2 < N$. In either case Step~4 gives a contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Reflection Bridge and Proof of Theorem~\ref{thm:main}}

For any integers $k, c$ and $N \ge 1$, the involution $x \mapsto N + 1 - x$ on $[1, N]$ maps solutions of $x + y + c = kz$ bijectively onto solutions of $x + y + c' = kz$ with $c' = (k - 2)(N + 1) - c$. Consequently $[1, N]$ admits a good $2$-colouring for $x + y + c = kz$ if and only if it admits one for $x + y = kz + b$ where $b = c - (k - 2)(N + 1)$.

\begin{lemma}[Arithmetic Reflection Bridge]\label{lem:bridge}
Let $k \ge 3$, let $c > c^*(k)$ be valid, and put $N = \LB(c, k)$. Then there exists an integer $b \ge 1$ such that:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item $c = (k - 2)(N + 1) + b$, and $b$ is even whenever $k$ is even;
\item if $b \ge k + 1$, then $N \ge n_1(k, b)$;
\item if $b \le k$, then $N \ge N_2(k, b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $b = c - (k - 2)(N + 1)$ and $H = \lfloor (2N - b)/k \rfloor$. Since $c + 2 = k(N + 1) - (2N - b)$, we have $\lceil (c + 2)/k \rceil = N + 1 - H$, and substituting into~\eqref{eq:lb} gives $N = \lceil (k(N + 1) - 2H + b)/k \rceil = N + 1 - \lfloor (2H - b)/k \rfloor$, so $\lfloor (2H - b)/k \rfloor = 1$, that is,
\begin{equation}\label{eq:window}
k \le 2H - b \le 2k - 1.
\end{equation}

\emph{Proof of $b \ge 1$ and parity.} If $b \le 0$, then~\eqref{eq:window} yields $2H \le 2k - 1 + b \le 2k - 1$, so $H \le k - 1$, $2N - b < k^2$, and $N < k^2/2$. Consequently $c = (k - 2)(N + 1) + b < (k - 2)(k^2 + 2)/2 \le c^*(k)$, contradicting $c > c^*(k)$. When $k$ is even, both $c$ and $k - 2$ are even, so $b = c - (k - 2)(N + 1)$ is even.

\emph{Case $b \ge k + 1$.} By~\eqref{eq:window}, $2H \ge k + b$, so $H \ge \lceil (k + b)/2 \rceil = h_0(k, b)$. Then $2N - b \ge k H \ge k h_0(k, b)$, giving $N \ge \lceil (k h_0(k, b) + b)/2 \rceil = n_1(k, b)$.

\emph{Case $1 \le b \le k$.} Assume for contradiction that $N \le N_2(k, b) - 1$. Then $c = (k - 2)(N + 1) + b \le (k - 2) N_2(k, b) + b$.
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item If $b$ is even, then $j_0(k, b) = k + 1$ and $N_2(k, b) = (k^2 + k + b)/2$, so $c \le (k - 2)(k^2 + k + b)/2 + b$, which increases with $b$. For even $k$, setting $b = k$ gives $c \le k(k^2 - 2)/2 = c^*(k)$; for odd $k$, $b \le k - 1$ gives $c \le (k^3 - 3k)/2 < c^*(k)$.
\item If $b$ is odd, then $k$ is odd, $j_0(k, b) = k + 2$, and $N_2(k, b) = (k^2 + 2k + b)/2$, so $c \le (k - 2)(k^2 + 2k + b)/2 + b$; setting $b = k$ gives $c \le k(k^2 + k - 4)/2 = c^*(k)$.
\end{itemize}
Every subcase contradicts $c > c^*(k)$, so $N \ge N_2(k, b)$.
\end{proof}

At $c=c^*(k)$, the two parity formulas give $b=k$ and $\LB(c^*(k),k)=N_2(k,k)-1$, so the upper-bound argument falls one point short, and a colouring survives at exactly this length.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/exceptions_k5_and_grid.png}

\caption{Left, exact Rado numbers at all $\val{fiveRows}$ displayed constants for $k=5$; the $\val{fiveExceptions}$ exceptions end at $c=\val{fiveLast}$, where $R=\val{fiveR}$ and $\LB=\val{fiveLB}$, the least valid cutoff is $\val{fiveCutoff}$, and equality also holds at $c=\val{fiveBefore}$. Right, the excess over the lower bound around each last exception; dots mark invalid constants, and blank cells on the left have negative $c$.}
\label{fig:empirical}
\end{figure}

\begin{table}[t]
\centering
\caption{Last exception, least valid cutoff, length at the exception, and the sufficient threshold of~\cite{ksh2023} ($k\ge5$) with its ratio to the cutoff.}
\label{tab:thresholds}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $c^*(k)$ & $\nu(k)$ & $\LB(c^*(k),k)$ & Sufficient & Ratio \\
\midrule
\valtable{thresholds}
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Part~(1) (Upper half).} Fix $k \ge 3$ and a valid constant $c > c^*(k)$, and set $N = \LB(c, k)$. By Lemma~\ref{lem:bridge}, the integer $b = c - (k - 2)(N + 1) \ge 1$ is even when $k$ is even, with $N \ge n_1(k, b)$ if $b \ge k + 1$ and $N \ge N_2(k, b)$ if $b \le k$. By Theorem~\ref{thm:reflected-large} (if $b \ge k + 1$) or Theorem~\ref{thm:reflected-small} (if $b \le k$, restricting any good colouring of $[1, N]$ to $[1, N_2(k, b)]$), no $2$-colouring of $[1, N]$ is good for $x + y = kz + b$. Reflecting via $x \mapsto N + 1 - x$, every $2$-colouring of $[1, N]$ has a monochromatic solution of $x + y + c = kz$, so $\mathrm{Forced}(c, k, N)$ holds.

For the reverse inequality (Lemma~2 of Martinelli and Schaal~\cite{ms2007}, formalized as \texttt{Rado\penalty5000{}Nu.\allowbreak{}lower}), put $A = \lceil (c + 2)/k \rceil$ and colour $x \in [1, N - 1]$ red if $x < A$ and blue if $x \ge A$. Any red triple $(x, y, z)$ satisfies $kz = x + y + c \ge c + 2$, contradicting $z \le A - 1$ since $k(A - 1) < c + 2$. Any blue triple satisfies $kz = x + y + c \ge 2A + c$, contradicting $z \le N - 1$ since $k(N - 1) < 2A + c$. So $\mathrm{Forced}(c, k, n)$ fails for every $n < N$, proving $R(c, k) = \LB(c, k)$.

\emph{Part~(2) (Lower half at $c = c^*(k)$).} Write $c^*(k) = km$, where $m = (k^2 + k - 4)/2$ for odd $k$ and $m = (k^2 - 2)/2$ for even $k$. Any solution $(x, y, z)$ of $x + y + c^*(k) = kz$ has $z = m + u$ with $x + y = ku$ and $u \ge 1$.

\emph{Odd $k = 2j + 1$ ($j \ge 1$).} Here $m = kj + 2j - 1 = k(j + 1) - 2$, and direct evaluation of~\eqref{eq:lb} gives $N = \LB(c^*(k), k) = k(j + 2) - 1 = m + k + 1$, so $1 \le u \le k + 1$. Colour $x \in [1, N]$ with colour~$1$ if $1 \le (x \bmod k) \le j$, or if $k \mid x$ and $x \ge k(\lfloor j/2 \rfloor + 2)$; colour~$0$ otherwise. Take a solution $(x, y, z) \in [1, N]^3$ with $x + y = ku$. If $x$ and $y$ are not multiples of $k$, their nonzero residues $r$ and $k - r$ modulo $k$ lie one in $[1, j]$ (colour~$1$) and one in $[j + 1, 2j]$ (colour~$0$), so the triple is not monochromatic. Otherwise $x = kv$ and $y = kv'$ with $v, v' \in [1, j + 1]$ and $u = v + v' \ge 2$. Then $z = m + u = k(j + 1) + (u - 2)$ has quotient $j + 1 \ge \lfloor j/2 \rfloor + 2$ and residue $u - 2 \in [0, 2j]$, so $z$ has colour~$1$ whenever $2 \le u \le j + 2$ (residue in $[0, j]$) and colour~$0$ whenever $j + 3 \le u \le k + 1$ (residue in $[j + 1, 2j]$). If $x$ and $y$ both have colour~$0$, then $v, v' \le \lfloor j/2 \rfloor + 1$, giving $u = v + v' \le j + 2$, so $z$ has colour~$1$. If $x$ and $y$ both have colour~$1$, then $v, v' \ge \lfloor j/2 \rfloor + 2$, giving $u = v + v' \ge 2\lfloor j/2 \rfloor + 4 \ge j + 3$, so $z$ has colour~$0$. No monochromatic solution exists.

\emph{Even $k \ge 4$.} Set $q = k(k - 2)/2$. Direct evaluation of~\eqref{eq:lb} gives $N = \LB(c^*(k), k) = q + 2k - 1 = m + k$, so $1 \le u \le k$. Colour $x \in [1, N]$ with colour~$0$ on $\{q + 1\} \cup [q + k, q + 2k - 2]$, and colour~$1$ elsewhere. Since $m = q + k - 1$, the values $z = m + u$ have colour~$0$ for $1 \le u \le k - 1$ and colour~$1$ for $u = k$ ($z = N$). A monochromatic colour-$1$ solution therefore needs $u = k$, hence $x + y = k^2$. Without $N$, every colour-$1$ element is at most $q + k - 1 = k^2/2 - 1$, so $x + y \le k^2 - 2 < k^2$; with $x = N = q + 2k - 1$, we get $y = k^2 - N = q + 1$, which has colour~$0$ (and $2N = k^2 + 2k - 2 > k^2$). A monochromatic colour-$0$ solution needs $u \le k - 1$, hence $x + y \le k(k - 1)$. However, $2(q + 1) = k^2 - 2k + 2 \equiv 2 \not\equiv 0 \pmod{k}$, while any other pair of colour-$0$ elements sums to at least $(q + 1) + (q + k) = k^2 - k + 1 > k(k - 1)$. Again no monochromatic solution exists.

In both parities, the interval $[1, \LB(c^*(k), k)]$ is not forced for $c^*(k)$; by monotonicity of $\mathrm{Forced}$, every $R$ satisfying $\mathrm{IsRado}(c^*(k), k, R)$ must exceed $\LB(c^*(k), k)$.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:nu_iff} and~\ref{cor:nu5}]
If $v > c^*(k)$, Part~(1) of Theorem~\ref{thm:main} gives $R(c, k) = \LB(c, k)$ for all valid $c \ge v$. Conversely, if $v \le c^*(k)$, then $c = c^*(k)$ is valid (clearly for odd $k$, and $c^*(k) = k(k^2 - 2)/2$ is even for even $k$) and fails $R(c, k) = \LB(c, k)$ by Part~(2), proving Corollary~\ref{cor:nu_iff}. For $k = 5$ this gives $c^*(5) = 65$, $\nu(5) = 66$, and $R(66, 5) = \LB(66, 5) = 19$, proving Corollary~\ref{cor:nu5}.
\end{proof}

\begin{theorem}[Value at the last exception]\label{thm:boundary-value}
For every integer $k \ge 3$, $R(c^*(k), k) = \mathrm{LB}(c^*(k), k) + 1$.
\end{theorem}
\begin{proof}
Put $L=\LB(c^*(k),k)$ and enlarge the interval to $M=L+1$, keeping $c=c^*(k)$ fixed. In the reflection formula this subtracts $k-2$ from $b=k$, so the reflected equation on $[1,M]$ is $x+y=kz+2$. Because $k(k+1)$ is even, $j_0(k,2)=k+1$ and $N_2(k,2)=(k(k+1)+2)/2$. The two formulas for $L$ in the proof of Part~(2) give $M-N_2(k,2)=k-1$ for odd $k$ and $M-N_2(k,2)=(k-2)/2$ for even $k$. Theorem~\ref{thm:reflected-small} with $b=2$ therefore forces a monochromatic solution inside $[1,M]$, and reflection carries it back without changing its colour. Since the colouring on $[1,L]$ avoids every solution, $R(c^*(k),k)=L+1$ for every $k\ge3$.
\end{proof}

\section{Computational Verification and Empirical Picture}\label{sec:compute}

Exact finite values come from the same two tests: a good colouring of $[1,n-1]$ gives a lower bound, and a search over the solution triples on $[1,n]$ shows that $n$ suffices. A triple with two distinct integers forces opposite colours on them, and a triple with one integer is already monochromatic. The search fixes the colour of a vertex of maximum degree by symmetry, propagates forced colours, and tries both colours at an undecided vertex when propagation stops; a monochromatic triple closes the branch. Restriction makes forcing monotone in the length, so bisection between a good and a forced length determines $R$.

Table~\ref{tab:thresholds} evaluates the formulas at $\val{tableRows}$ multipliers. The ratio of the sufficient threshold of Kim, Song, and Hwang~\cite{ksh2023} to the least valid threshold tends to $4$, since the respective cubic coefficients are $2$ and $1/2$; it equals $\val{ratio5}$, $\val{ratio30}$, and $\val{ratio1000}$ at $k=5,30,1000$, and Figure~\ref{fig:bounds} plots the two parity subsequences.

The full enumeration covers $\val{gridRows}$ valid pairs for $3\le k\le9$ and $0\le c\le c^*(k)+20$. In increasing order of $k$, the exception counts are $\val{exceptionCounts}$, all at or below $c^*(k)$ with irregular gaps (Figure~\ref{fig:empirical}), and the boundary values $R=\val{boundaryR}$ exceed the corresponding lower bounds $\val{boundaryLB}$ by one. A separate test finds no monochromatic triple among all $\val{boundaryTriples}$ triples with $x\le y$ in the boundary colourings for $3\le k\le30$. For $3\le k\le40$, the bridge inequalities hold in $\val{bridgeChecks}$ valid cases with $c^*(k)<c\le c^*(k)+3k^2$, and both reflected constants at the boundary, together with the parity formulas for its length, were checked through $k=200$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Rado\penalty5000{}Nu} ($76$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 7/7 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($14$ definitions ($11$ core + $3$ supporting), $7$ theorem signatures), $6$ of $6$ sanity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/rado-numbers-last-exception}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Exact Last Exception for Every $k \ge 3$ & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}R17\_\allowbreak{}3\_\allowbreak{}1\_\allowbreak{}rado} \\
Corollary~\ref{cor:nu_iff}: Threshold Characterization $\nu(k)$ & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}nu\_\allowbreak{}iff} \\
Corollary~\ref{cor:nu5}: Resolution of the Conjecture $\nu(5) = 66$ & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}nu\_\allowbreak{}5\_\allowbreak{}eq\_\allowbreak{}66} \\
Theorem~\ref{thm:reflected-large}: Reflected-Equation Forcing for $b \ge k + 1$ & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}thm1} \\
Theorem~\ref{thm:reflected-small}: Reflected-Equation Forcing for $1 \le b \le k$ & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}thm2} \\
Lemma~\ref{lem:bridge}: Arithmetic Reflection Bridge & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}lemma\penalty5000{}A} \\
Theorem~\ref{thm:boundary-value}: Value at the last exception & Lean kernel & \texttt{Rado\penalty5000{}Nu.\allowbreak{}boundary\_\allowbreak{}value} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}\label{sec:prior}

Jones and Schaal~\cite{js2004} related finiteness to parity and predicted eventual equality for each multiplier, and Martinelli and Schaal~\cite{ms2007} identified the candidate value. For $k=3$, K\'ezdy, Snevily, and White~\cite{ksw2009} propagate colours along intervals: their Theorem~1 treats $c>48$, and they work out $c=24$ and leave the other cases in $13\le c\le48$ to the reader, an interval our enumeration checks independently. For $k=2m+1$, their Proposition~1 gives equality at $c=mk^2$ and Proposition~2 gives strict inequality at $c=mk^2+1$ when $m\ge2$, an explicit earlier exception that by their printed constants lies $k^2-2k-1$ below $c^*(k)$.

For even $c$ and $k=4$, Guo~\cite{guo2010} proves $R(c,4)=\lceil(3c+2)/8\rceil$ for $c\ge34$ (Theorem~2, p.~258). This expression equals \eqref{eq:lb} on each even residue class modulo $8$, since adding $8$ to $c$ adds $3$ to both bounds. The finite values at $c=28,30,32$ in the Remark of Kim, Song, and Hwang~\cite{ksh2023} place the last exception at $28$ and the least valid cutoff at $30$. The colour lists on $[1,19]$ in the Example after the same Remark omit $x=\val{omitted}$: colour $0$ there makes $(10,10,17)$ monochromatic, whereas colour $1$ gives our odd boundary colouring with the colours interchanged, so the completed example has the stated property. Finally, Kim, Hwang, and Song~\cite{khs2022} study the complementary regime $k\ge c+6$ for positive odd $c,k$; we use their abstract for this range only.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/bound_comparison.png}

\caption{The least valid cutoff and the sufficient bound of Kim, Song, and Hwang~\cite{ksh2023}. The two parity subsequences approach the same limiting ratio at different rates.}
\label{fig:bounds}
\end{figure}

\paragraph{Remaining question.}
The endpoint and its value are determined for every multiplier; however, the argument does not cover the individual values at $0<c<c^*(k)$, where agreement with the lower bound at one constant does not imply it at the next valid one.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The companion archive contains the manuscript, the figure sources and the exact enumeration; running \texttt{python3 compute.py} regenerates the numerical data behind the tables and plots. Zenodo archives the original core Lean library with 68 verified declarations at \url{https://doi.org/10.5281/zenodo.24490762}. Its Palomar registration records mechanical Lean checking and automated editorial review.

The bundled Lean library adds \path{RadoNu/BoundaryValue.lean}, which proves Theorem~\ref{thm:boundary-value}. Core Lean checks all seven numbered results. The audit covers 70 declarations using only the standard axioms. The README gives the Lean 4.35.0 commands that compile the modules against Init and run \texttt{lean RadoNu/\allowbreak{}Verify.lean}.

Generated and checked by AI research systems. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 30, 2026}


\end{document}